\documentclass[11pt,a4paper]{article}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Op}{\operatorname{Op}^{\mathrm W}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\title{Coherent-Center Calibration and the Finite\\Null-Cone Clock}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a positive receiver reproduce the classical area-loss values at the nominal centers of coherent preparations of a quantized null cone? We consider a fixed-density, capped incoming cone, classically restricted to one exact geodesic polarization and one smooth angular section, with all radial pairs in a finite cosine menu quantized. For every such menu containing a nonconstant mode, we construct physical parameters and two preparations, a vacuum and a phase-randomized coherent ring, for which the answer is negative even for the unweighted spherical area loss. The full positive uncut clock has finite expectation on these preparations, and the calibration gap persists under a sufficiently large finite clock spectral cap. The key estimate controls the spectral exponential of an arbitrary positive semidefinite quadratic bounded strictly by the identity, including singular and noncommuting partial focusing matrices. In the constructed overlap the Weyl area-loss operator is itself positive. The obstruction is to the additional bare-center calibration requirement, not to Weyl quantization or the full gravitational theory.
\end{abstract}

\section{Question and main result}

The null-cone canonical construction of Chandrasekaran \cite{Chandra} expresses the area lost under a calibrated infinitesimal inward displacement in terms of an integral of the shear. At fixed corner area density, one may examine the distinction between a classical response, its Weyl quantization, and a positive receiver constrained to assign to a coherent preparation the value of the classical response at its center. These are different requirements. In particular, the last is not implied by the Weyl prescription or by estimates using nonnegative Gaussian Wigner densities. We ask whether this additional calibration can be imposed, even at a finite reading of the positive clock of \cite{Chandra}.

We use the exact incoming characteristic chart of that work, at fixed round density and with a strictly positive outer cut. We restrict the classical data to one geodesic polarization, one smooth angular section, and the full radial cosine menu from zero through a finite integer $N$. All $N+1$ radial canonical pairs in this restriction are quantized. This is not a projection of the full nonlinear quantum theory onto sharp values of the discarded pairs. The actual total first-order area loss, divided by its shear-free value, is
\begin{equation}
 f_{\mathrm{glob}}=\frac1{4\pi}\int_{S^2}e^{-\Xi_y(1)}\,\epsilon_0(y),
 \label{eq:glob}
\end{equation}
where $\epsilon_0$ is the round area form of total integral $4\pi$ and $\Xi_y(v)$ is the generator-wise focusing. The angular integral is unweighted. We specify $\Xi$ and its canonical normalization below.

A coherent center is a phase-space point in a specified dimensionless canonical frame, with coherent-state noise fixed by $[\widehat Q,\widehat P]=i$. By \emph{bare-center calibration} we mean that one positive receiver $E$ should have expectation equal to \eqref{eq:glob} evaluated at that nominal point, and should reproduce the corresponding average for a randomized preparation. For definiteness $E$ can be a positive contraction; the lower bound will require only positivity and finite expectations. We do not assume this calibration is a physical axiom. It is an explicitly imposed observation contract, to be tested for compatibility.

\begin{theorem}[Global finite-clock calibration obstruction]\label{thm:main}
Fix $N\geq1$, an outer cut $0<\epsilon<1$, and positive $G_N,\hbar$. For any $\eta\in(1/2,1)$ and $u>0$, there exist a finite smooth angular cutoff, a positive corner radius $R$, and a canonical frame on the complete retained radial sector such that the following hold.

The full radial vacuum $\rho_0$ and the phase-randomized coherent ring $\rho_u$ in one collective nonconstant pair, with complex coherent radius $\sqrt u$ and every other pair in its frame vacuum, have nominal responses $1$ and
\begin{equation}
 F_t(u)=\frac1{4\pi}\int_{S^2}e^{-2\eta b_t(y)^2u}\epsilon_0(y)
       <e^{-u}.
 \label{eq:F}
\end{equation}
Here $b_t$ is a smooth angular cutoff equal to one outside a cap of radius $2t$ and zero on a smaller cap. Every positive receiver approximating both nominal responses with absolute error $\delta$ satisfies
\begin{equation}
 \delta\ \geq\frac{e^{-u}-F_t(u)}{1+e^{-u}}>0. \label{eq:floor}
\end{equation}
The actual uncut positive clock in this restricted representation is densely defined, with both preparations having clock expectation at most
\begin{equation}
 M= R(1-\epsilon)(1-\eta)^{-(N+1)}
                 \exp\!\left(\frac{2\eta u}{1-\eta}\right).
 \label{eq:M}
\end{equation}
After projecting both preparations by its spectral projection onto $[0,L]$ and normalizing, a strictly positive error bound for the same nominal targets persists whenever
\begin{equation}
 L>\frac{M}{1-e^uF_t(u)}. \label{eq:L}
\end{equation}
It approaches \eqref{eq:floor} as $L\to\infty$. The actual Weyl-ordered loss in this example is positive.
\end{theorem}

All choices are finite. We do not undertake the limit of infinitely many radial modes at fixed physical parameters, quantize the second polarization or corner variables, or identify the projected preparations with states of a full gravitational causal diamond. The construction tests a named additional calibration in an exact restricted model. It neither claims a universal obstruction to measurement of area nor contradicts the estimates in \cite{Chandra}.

\section{Characteristic data and the global shape}

Fix corner density $R^2\epsilon_0$, with total area $4\pi R^2$, and fix the angular identification and the other corner data of the incoming chart. The conformal shape itself may fluctuate. The two shape coordinates of \cite[Eq.~(4.17)]{Chandra} have target metric $d(z^1)^2+e^{2z^1}d(z^2)^2$. The line $z^2=0$ is totally geodesic, with unit tangent metric, so its scalar characteristic transfer is exact.

To obtain a globally smooth angular section on the sphere, choose a point $o$ and a smooth orthonormal frame of the reference round metric $g_0$ on $S^2\setminus\{o\}$, for example its stereographic frame. Let $A$ be the symmetric trace-free endomorphism with eigenvalues $1,-1$ in this frame. For small $t>0$, choose $b_t$ smooth, between zero and one, zero on the radius-$t$ cap and one outside the radius-$2t$ cap. Set
\[
 I_t=\int_{S^2}b_t^2\epsilon_0,\qquad
 \chi_t=b_t/\sqrt{I_t},\qquad \chi_*=\frac1{\sqrt{I_t}}.
\]
The endomorphism $\chi_t A$, extended by zero, is smooth on the sphere. Prescribe the shape metric as
\begin{equation}
 \overline q(v,y)(X,Y)
 =g_0\bigl(X,\exp[\chi_t(y) z(v)A(y)]Y\bigr).
 \label{eq:shape}
\end{equation}
It is positive definite and has determinant one relative to $g_0$. This construction makes no assumption of a globally nonvanishing polarization frame, and requires no angular discontinuity. Each chosen finite cap gives smooth data.

For the actual symmetric characteristic triangle of \cite[Appendix A.4]{Chandra}, put $d=1-\epsilon$, $D=d/2$, $w=1-r-l$, $s=r-l$, with $r,l\geq0$, $r+l\leq d$. In the geodesic polarization, its scalar field satisfies
\begin{equation}
 Z_{rl}=\frac{Z_r+Z_l}{w},\qquad W=wZ,\qquad W_{ww}-W_{ss}=0.
 \label{eq:wave}
\end{equation}
The second relation follows directly by rewriting the first in $(w,s)$. Along the side $r+l=d$, the canonical value and momentum are
\begin{equation}
 Q=Z,\qquad P=-\frac{\epsilon^2 R^2}{8\pi G_N}Z_w,
 \qquad W|_{w=\epsilon}=\epsilon Q,\quad W_w|_{w=\epsilon}=Q-bP,
 \quad b=\frac{8\pi G_N}{\epsilon R^2}.
 \label{eq:canonical}
\end{equation}
The symmetric chart for one cone uses only the half-side $r\in[0,D]$ in the symplectic pairing. Let
\begin{equation}
 f_0(r)=\sqrt{2/d},\qquad
 f_n(r)=\frac{2}{\sqrt d}\cos(k_n(2r-d)),\quad k_n=\frac{n\pi}{d},
 \qquad 1\le n\le N.
 \label{eq:cos}
\end{equation}
These are orthonormal on the half-side and extend by reflection to the other half. The nonconstant derivatives are mutually orthogonal with squared norms $4k_n^2$. The actual separable data are
\begin{equation}
 Q(r,y)=\chi_t(y)\sum_{n=0}^N q_n f_n(r),\qquad
 P(r,y)=\chi_t(y)\sum_{n=0}^N p_n f_n(r).
 \label{eq:initial}
\end{equation}
Because $\int\chi_t^2\epsilon_0=1$, the one-form $\int\epsilon_0\int_0^D P\,\delta Q\,dr$ is exactly $\sum p_n\delta q_n$. This fixes $[\widehat q_n,\widehat p_m]=i\hbar\delta_{nm}$ without an additional scale. Reflection symmetry gives identical axis profiles. On either axis $w=v$, $s=\pm(1-v)$, solution of \eqref{eq:wave} using \eqref{eq:canonical} yields the common scalar profile, with $\chi_t$ omitted,
\begin{align}
 z(v)&= f_0(q_0-bp_0+b\epsilon p_0/v)
        +\sum_{n=1}^N\big(F_n(v)q_n+bH_n(v)p_n\big),\label{eq:z}\\
 F_n(v)&=\frac{2(-1)^n}{\sqrt d\,v}
       \left(\epsilon\cos^2\theta_n+k_n^{-1}\sin\theta_n\cos\theta_n\right),
 \qquad \theta_n=k_n(v-\epsilon), \notag\\
 H_n(v)&=-\frac{2(-1)^n}{\sqrt d\,k_n v}\sin\theta_n\cos\theta_n .
 \notag
\end{align}
In fact $W_w=Q-bP$ is the derivative initial datum for each wave oscillator, and its spatial cosine on either axis is $(-1)^n\cos\theta_n$. The constant mode is the actual zero-frequency solution, not an incorrectly normalized limit of $f_n$.

The focusing in \cite[Eqs.~(3.26), (C.22)]{Chandra} is exactly
\begin{equation}
 \Xi_y(v)=\frac{\chi_t(y)^2}{4}\int_\epsilon^v s\,z'(s)^2\,ds.
 \label{eq:Xi}
\end{equation}
For \eqref{eq:shape}, the squared trace contraction of the logarithmic radial derivative is $2\chi_t^2 z'^2$, giving the factor $1/4$ in \eqref{eq:Xi}. Angular derivatives of the fixed frame do not enter this generator-wise focusing expression. All profiles are smooth at fixed $\epsilon>0$ and finite phase vectors give finite focusing. The incoming expansion remains positive by the exponential slope relation in \cite[Eq.~(3.26b)]{Chandra}. This is a capped incoming chart, not a claim about smooth vertices or a bounded full spacetime. The actual uniform-displacement loss of \cite[Eq.~(4.37)]{Chandra} is $2R\int e^{-\Xi_y(1)}\epsilon_0$, thus \eqref{eq:glob}.

\section{Full radial canonical normal form}

The flux identity of \cite[Eq.~(C.34)]{Chandra} follows in the polarized scalar equation by differentiation:
\[
 \partial_l(w^4 Z_r^2)+\partial_r(w^4 Z_l^2)
       =-2w^3(Z_r-Z_l)^2.
\]
Integration over the triangle yields
\[
 \epsilon^4\int_0^d(Z_r^2+Z_l^2)dr\le
 2\int_\epsilon^1 v^4 z'(v)^2dv
 \le2\int_\epsilon^1 v z'(v)^2dv,
\]
where the scalar angular factor has been omitted. On the outer side $Q_r=Z_r-Z_l$ and $(2b/\epsilon)P=Z_r+Z_l$. The sum of squares is half the sum of these squared combinations, and symmetry doubles the half-side integral. Thus with the angular factor omitted the scalar integral in \eqref{eq:Xi} is at least
\[
 \frac{\epsilon^4}{2}\sum_{n=1}^N k_n^2 q_n^2
   +\frac{\epsilon^4}{8}\Big(\frac{2b}{\epsilon}\Big)^2
                            \sum_{n=0}^N p_n^2 .
\]
This controls the whole form, irrespective of mixed radial terms.

Squeeze and nondimensionalize every pair by $q_n=\sqrt{b\hbar}\,x_n$,
$p_n=\sqrt{\hbar/b}\,\kappa_n$, so $[x_n,\kappa_m]=i\delta_{nm}$. Put
$\lambda=b\hbar$, $\xi=(x_1,\ldots,x_N,\kappa_1,\ldots,\kappa_N)^T$,
$r_0=\kappa_0$. The actual partial quadratic is
\begin{align}
 \Xi_y(v)&=\lambda\chi_t(y)^2 X(v;\xi,r_0),\label{eq:X}\\
 X(v;\xi,r_0)&=\frac14\int_\epsilon^v s
             \big(l(s)^T\xi+h_0(s)r_0\big)^2 ds,\notag\\
 l&=(F_1',\ldots,F_N',H_1',\ldots,H_N')^T,\qquad
 h_0(s)=-f_0\epsilon/s^2 .\notag
\end{align}
The matrices of $X$ are independent of physical $\lambda$ and angular cutoff. The preceding flux computation implies
\begin{equation}
 X(1)\ge\frac{\epsilon^4}{2}\sum_{n=1}^N k_n^2 x_n^2
             +\frac{\epsilon^2}{2}\sum_{n=0}^N\kappa_n^2.
 \label{eq:lower}
\end{equation}
The coordinate $x_0$ drops out of the derivative in \eqref{eq:z}, but its conjugate momentum does not. On $(\xi,r_0)$ the full form is positive definite. Write
\[
 X(1)=\xi^TB\xi+2r_0h^T\xi+er_0^2,\quad
 v_0=B^{-1}h,\quad \zeta=e-h^TB^{-1}h>0 .
\]
A square completion must be a canonical change on \emph{all} pairs, not a conditional freezing of $r_0$. If $J$ denotes the standard symplectic matrix on the nonconstant pairs, the map
\begin{equation}
 \xi'=\xi+v_0r_0,\qquad r_0'=r_0,\qquad
 x_0'=x_0+v_0^TJ\xi
 \label{eq:shear}
\end{equation}
is symplectic: $\{\xi',x_0'\}=J(-Jv_0)-v_0=0$,
$\{\xi',\xi'^T\}=J$, $\{x_0',r_0'\}=1$, with the remaining cross brackets zero. It transforms $X(1)$ to $\xi'^TB\xi'+\zeta (r_0')^2$.

Apply Williamson's symplectic normal form \cite{Williamson} to the entire matrix $B>0$, giving coefficients $\nu_j>0$ on each paired coordinate, $j=1,\ldots,N$. This follows by orthogonal skew-block reduction of $B^{1/2}JB^{1/2}$ and congruence back to canonical variables. Put $\nu_{\max}=\max_j\nu_j$. Scale the remaining canonical pair as
$r_0'=\sqrt{\nu_{\max}/\zeta}\,P_0$, $x_0'=\sqrt{\zeta/\nu_{\max}}\,Q_0$.
In the resulting dimensionless frame $z=(Q_0,\ldots,Q_N,P_0,\ldots,P_N)$ the final form is exactly
\begin{equation}
 \Xi_y(1)=\lambda\chi_t(y)^2
          \left[\nu_{\max}P_0^2+
                 \sum_{j=1}^N\nu_j(Q_j^2+P_j^2)\right].
 \label{eq:normal}
\end{equation}
Every linear canonical change is implemented by a metaplectic unitary in this finite system, as in the standard Weyl calculus \cite{Folland}. All pairs remain quantum, including a normalizable vacuum of the transformed constant pair when we choose the preparations below.

Choose $t$ small enough to be specified in Section~\ref{sec:obs}, then fix $R$ so that
\begin{equation}
 \lambda\chi_*^2\nu_{\max}=\eta,\qquad
 R^2=\frac{8\pi G_N\hbar\,\chi_*^2\nu_{\max}}{\epsilon\eta}.
 \label{eq:tune}
\end{equation}
For each finite $N$ this is a genuine positive radius. In particular $1/2<\eta<1$ is attainable, not an arbitrarily assumed oscillator coefficient. In the final frame let $B_y(v)$ denote the real matrix of $\Xi_y(v)$. Equations \eqref{eq:X} and \eqref{eq:normal} imply
\begin{equation}
 0\le B_y(v)\le B_y(1)\le\eta I .
 \label{eq:matrix}
\end{equation}
These are classical matrix inequalities preserved by the full linear congruence. They do \emph{not} imply exponential inequalities of noncommuting quantum operators. We prove the necessary spectral estimate next.

\section{A uniform spectral exponential estimate}

\begin{lemma}[Coherent vectors in positive exponential domains]\label{lem:exp}
Let $C$ be any real symmetric $2m$-dimensional matrix with
$0\le C\le\eta I$, $0<\eta<1$. Use dimensionless canonical commutators $[Q_j,P_k]=i\delta_{jk}$ and the positive self-adjoint quadratic
$H_C=\Op(z^TCz)$. For every standard multimode coherent vector $|c\rangle$ of real phase-space center $c$,
\begin{equation}
 \|e^{H_C/2}|c\rangle\|^2
 \le (1-\eta)^{-m}
        \exp\!\left(\frac{\eta|c|^2}{1-\eta}\right).
 \label{eq:lemma}
\end{equation}
This is the actual positive spectral form, also when $C$ is singular.
\end{lemma}

\begin{proof}
First let $C>0$ and write $S^TCS=\diag(\nu_1,\ldots,\nu_m,\nu_1,\ldots,\nu_m)$ in a Williamson frame. The Weyl symbol of the bounded heat operator $e^{-sH_C}$, for $s\ge0$, is
\begin{align}
 A(s)e^{-z^TT(s)z},\quad
 A(s)&=\prod_i\sech(s\nu_i),\notag\\
 T(s)&=S^{-T}\diag(\tanh(s\nu_i),\tanh(s\nu_i))S^{-1}.
 \label{eq:heat}
\end{align}
Here and below paired diagonal entries are in canonical block order. Indeed, in one pair the scalar quadratic heat symbol for $\nu(Q^2+P^2)$ has prefactor $\sech(s\nu)$ and exponent $-\tanh(s\nu)(Q^2+P^2)$, by the Mehler kernel. It also follows by solving the quadratic Weyl heat equation with initial symbol 1: for ansatz $A e^{-\beta(Q^2+P^2)}$ the coefficients satisfy $\beta'=\nu(1-\beta^2)$ and $A'/A=-\nu\beta$. The product heat kernel and metaplectic covariance give \eqref{eq:heat}.

In the original coordinates the standard coherent Wigner density is precisely $\pi^{-m}e^{-|z-c|^2}$. Gaussian integration, for $s\ge0$, yields the actual heat expectation
\begin{equation}
 L_c(s)= A(s)\det(I+T(s))^{-1/2}
           \exp[-c^TT(s)(I+T(s))^{-1}c].
 \label{eq:Laplace}
\end{equation}
There is no covariance assumption about the coherent state expressed in the Williamson coordinates.

For real $s\in(-1/\eta,0]$ one has $0\le -T(s)\le |s|C\le |s|\eta I$, by the scalar inequality $\tanh(|s|\nu_i)\le |s|\nu_i$ followed by congruence. Thus all real denominators of \eqref{eq:Laplace} remain nonzero there and the positive square-root branch is real analytic throughout $(-1/\eta,\infty)$, with a local holomorphic continuation near each point of this real interval. We must still justify that evaluating this formula at negative $s$ gives a finite \emph{spectral} exponential expectation.

Let $\mu_c$ be the positive spectral probability measure of $H_C$ in $|c\rangle$. At $s>0$, the $j$th derivative of the heat expectation is $(-1)^j\int E^j e^{-sE}\,d\mu_c(E)$. Monotone convergence as $s\downarrow0$, with analyticity of \eqref{eq:Laplace}, gives the finite moments $\int E^j\,d\mu_c(E)=(-1)^j L_c^{(j)}(0)$ for every $j$. The Taylor series near zero and monotone summation of the positive exponential series now give $\int e^{rE}d\mu_c(E)=L_c(-r)$ for small $r>0$.

For clarity, let $r_*=\sup\{r\ge0:\int e^{rE}d\mu_c<\infty\}$. It is positive. On $0<r<r_*$ the moment generating function is analytic locally by domination by a larger finite exponential, and agrees with $L_c(-r)$ on the common real interval by analytic uniqueness. If $r_*<1/\eta$, monotone limits of its derivatives as $r\uparrow r_*$ would yield every finite tilted moment $\int E^j e^{r_*E}d\mu_c$ equal to the corresponding derivatives of the real-analytic expression at $r_*$. This expression has a Taylor expansion of positive radius there. Summing its positive monomial moments under the tilted measure by monotone convergence therefore gives $\int e^{(r_*+h)E}d\mu_c<\infty$ for small $h>0$, a contradiction. Hence $r_*\ge1/\eta$, and evaluation at $r=1$ is justified. This argument requires only real-axis analytic continuation and positivity, not a claimed complex disk free of all possible denominator zeros.

At $s=-1$, put $U=-T(-1)$. The form is $0\le U\le C\le\eta I$ and $A(-1)\le1$. Consequently
\[
 \int e^E\,d\mu_c
 =A(-1)\det(I-U)^{-1/2}\exp[c^TU(I-U)^{-1}c]
 \le (1-\eta)^{-m}e^{\eta|c|^2/(1-\eta)} .
\]
The determinant bound uses $2m$ real coordinates. The last exponent uses scalar calculus of $U$ itself. At no step have we exponentiated an operator comparison of unrelated quadratics.

For $C\ge0$ possibly singular, take $C_h=C+hI$ with $h>0$ and $\eta+h<1$. On the finite Hermite span every real symmetric quadratic changes total excitation by at most two and has norm at most $K(M+2)$ on levels at most $M$, by the usual creation and annihilation formulas. Iteration bounds the norm of its $j$th power there by $K^j\prod_{i=0}^{j-1}(M+2i+2)$ times the original norm. Each finite Hermite vector is thus analytic for the symmetric quadratic, and Nelson's analytic vector theorem \cite{Nelson} gives essential self-adjointness on this common span. Since $C$ factors as a sum of real linear squares, its closure is nonnegative. This holds also for $C_h$.

On the common core $H_{C_h}f=H_C f+hH_I f\to H_C f$. The resolvent identity on the dense range of $(H_C+i)$ applied to core vectors, with the resolvents uniformly bounded by one, gives strong resolvent convergence. Bounded continuous spectral tests in a fixed vector consequently converge. Apply this to $\min(e^E,A)$ on $E\ge0$, first let $h\downarrow0$ in the bound just proved with $\eta+h$, and then $A\uparrow\infty$ by monotone convergence. This proves \eqref{eq:lemma} for the actual singular quadratic, without a fictitious invertible symplectic squeeze in a degenerate direction.
\end{proof}

This estimate is uniform in all orientations and ranks of the partial matrices, even if they fail to commute. In particular it covers the cyclic coordinate of the final form, the zero angular cap, and the initial radial cut.

\section{The uncut clock in the retained sector}

In the scalar polarization, \cite[Eq.~(4.18)]{Chandra} is the integral of squares of the Hermitian linear derivative of the profile. A real linear square equals its Weyl quadratic exactly. Thus the actual partial focusing operator is $H_{B_y(v)}$ in the notation of Lemma~\ref{lem:exp}, not the Weyl exponential of its classical quadratic. At fixed round density the ordering of the source's positive clock \cite[Eqs.~(5.4)--(5.5)]{Chandra} reduces to the quadratic form
\begin{equation}
 {\mathfrak C}[\psi]=\frac{R}{4\pi}\int_{S^2}\epsilon_0(y)
                  \int_\epsilon^1\|e^{H_{B_y(v)}/2}\psi\|^2\,dv .
 \label{eq:clock}
\end{equation}
This uses the full sphere and the uncut positive spectral exponential. The matrix dependence is measurable by the same common-core strong-resolvent argument as in the lemma. By \eqref{eq:matrix} and \eqref{eq:lemma},
\begin{equation}
 {\mathfrak C}[|c\rangle]\le
 R(1-\epsilon)(1-\eta)^{-(N+1)}
          \exp\!\left(\frac{\eta|c|^2}{1-\eta}\right).
 \label{eq:clockbound}
\end{equation}
The estimate includes every angle and every partial cut, including singular matrices. The finite coherent span is dense (orthogonality to the coherent family makes every coefficient of the entire Bargmann series vanish). It lies in the form domain by the integrated graph norm. The positive form is closed as the increasing limit of bounded forms with the spectral focusing exponential cut at a finite maximum. Explicitly a Cauchy sequence in the limiting form norm plus Hilbert norm converges in each bounded cutoff form norm, and taking a supremum preserves the uniform Cauchy bound. Monotone convergence gives \eqref{eq:clock}. Therefore it defines a densely defined positive self-adjoint operator $\widehat{\mathfrak C}$ by the closed form representation theorem. No density result for the unprojected full nonlinear gravitational clock is inferred.

The bound \eqref{eq:clockbound} applies to every coherent state in the final \emph{whole} canonical frame, including a normalizable transformed constant-pair vacuum. In particular the vacuum and all phases of a ring with $|c|^2=2u$ obey the same bound $M$ from \eqref{eq:M}. The mixed-state clock expectation obeys this bound too by integration of the positive spectral forms. These facts use no simultaneity of the partial oscillator spectral bases or operator exponential monotonicity.

\section{Global calibration and the actual spectral cap}\label{sec:obs}

Fix a nonconstant index $j_*$ with $\nu_{j_*}=\nu_{\max}$. Take the density $\rho_0$ of the standard full-frame vacuum. In the pair $j_*$ alone, use a coherent ring with complex radius $\sqrt u$ and uniform phase while every other pair is in its frame vacuum. Denote its density by $\rho_u$. The ring comprises ordinary coherent states in the full representation. In particular spectator centers vanish, but not their quantum fluctuations.

From \eqref{eq:normal}--\eqref{eq:tune}, the ring's classical center focusing is $2\eta b_t(y)^2u$, independent of phase, while the vacuum center has zero focusing. The corresponding nominal global targets are $F_t(u)$ in \eqref{eq:F} and $1$. Let $a_t=2\pi(1-\cos(2t))$ be the area of the larger cap. On the complement $b_t=1$, and on the entire cap (including its transition) the exponential lies between $e^{-2\eta u}$ and 1. Thus
\[
 e^{-2\eta u}\le F_t(u)
 \le e^{-2\eta u}+\frac{a_t}{4\pi}(1-e^{-2\eta u}).
\]
Since $e^{-2\eta u}<e^{-u}$, choose one finite $t>0$ with
$a_t/(4\pi)<(e^{-u}-e^{-2\eta u})/(1-e^{-2\eta u})$. This is the promised cap choice, made before the radius tuning in \eqref{eq:tune}. It yields $F_t(u)<e^{-u}$ strictly. The entire cap and transition are counted; there is no angular postselection or zero-area limit used in the final model.

The exact coherent expansion gives the order of normalized density matrices
\begin{equation}
 \rho_u=e^{-u}\sum_{j\ge0}\frac{u^j}{j!}
          |j_{j_*},0_{\mathrm{others}}\rangle
          \langle j_{j_*},0_{\mathrm{others}}|
          \ \ge\ e^{-u}\rho_0 .
 \label{eq:ring}
\end{equation}
For any positive receiver $E$, the expectations therefore satisfy
$\tr(E\rho_u)\ge e^{-u}\tr(E\rho_0)$. The same holds for unbounded positive receivers with finite expectations by spectral truncation. If both nominal responses are reproduced to absolute error $\delta$, then
\[
 F_t(u)+\delta\ge e^{-u}(1-\delta),
\]
which rearranges to \eqref{eq:floor}. This inequality requires only one and the same positive receiver, not any detailed measurement architecture.

The spectral Markov bound from \eqref{eq:M} applies to both densities. Let $P_L=\mathbf1_{[0,L]}(\widehat{\mathfrak C})$ and
\[
 a_L=\tr(P_L\rho_0),\quad b_L=\tr(P_L\rho_u),\qquad
 \rho_{0,L}=P_L\rho_0 P_L/a_L,\quad
 \rho_{u,L}=P_L\rho_u P_L/b_L.
\]
For $L>M$ the normalizations are nonzero since $a_L,b_L\ge1-M/L$. The congruence of \eqref{eq:ring}, with normalization, yields
\begin{equation}
 \rho_{u,L}\ge c_L\rho_{0,L},\qquad c_L=e^{-u}a_L/b_L.
\end{equation}
No commutation between the clock and the oscillator number operators, or between the clock and the phase mixture, has been assumed. Any positive receiver (even depending on $L$) whose two expectations approximate the same nominal targets must now have error at least
\[
 \frac{c_L-F_t(u)}{1+c_L}.
\]
Since $b_L\le1$ and $a_L\ge1-M/L$, condition \eqref{eq:L} suffices for strict positivity. Further $a_L,b_L\to1$ as $L\to\infty$, so this lower bound approaches \eqref{eq:floor}. The projected states need not be coherent; the labels in the calibration contract are the original nominal preparation centers. We make no assertion about a receiver whose target is redefined to be some other response of the conditional state after the clock projection.

Finally, the actual Weyl operator of the suppression in this construction is positive. In the frame \eqref{eq:normal}, its angular integrand is a product of the positive multiplier $\exp[-\eta b_t^2P_0^2]$ and individual Gaussian Weyl operators of paired coefficients $0\le\eta_j b_t^2\le\eta<1$. The latter have oscillator eigenvalues
\[
 (1+\gamma)^{-1}\left(\frac{1-\gamma}{1+\gamma}\right)^n
 \quad(n=0,1,\ldots),\qquad \gamma=\eta_j b_t^2 .
\]
For example for $\gamma<1$ they follow immediately by taking $s=\operatorname{arctanh}\gamma$ in the scalar heat symbol \eqref{eq:heat} with unit oscillator coefficient and dividing out $\sech s$. For $\gamma=0$ the operator is identity. Metaplectic covariance and positive angular averaging preserve this positivity. The obstruction \eqref{eq:floor} thus genuinely concerns the additional calibration, not negative eigenvalues of this actual loss. This completes Theorem~\ref{thm:main}.

\section{The one-pair threshold and scope}

If one instead classically retains just one nonconstant radial pair and chooses a local positive test supported entirely in an angular plateau, normalizing its zero-data value gives the symbol $e^{-\eta(Q^2+P^2)}$ in the final Williamson frame. The same exact scalar flux bound and characteristic transfer establish a positive final matrix and enable tuning its $\eta$ proportional to $G_N\hbar/R^2$. The nominal center response is exactly $e^{-2\eta u}$ for $u=|\alpha|^2$. Equation \eqref{eq:ring} then shows that exact all-coherent calibration by a positive receiver is impossible for $\eta>1/2$.

Conversely if $0\le\eta\le1/2$, the positive effect $(1-2\eta)^{\widehat n}$ has the required response by the coherent Poisson generating function. At $\eta=1/2$ this denotes the vacuum projector. Hence the one-pair unprojected all-coherent threshold is sharp. For $1/2<\eta<1$, the one-pair Weyl suppression itself remains positive and Lemma~\ref{lem:exp} again ensures finite actual uncut-clock expectation on the two preparations. This is the local special case of the same calibration question, not an additional theory of detector response.

The full retained radial theorem removes both the restriction to a single radial plane and the local angular test. It relies on tunable finite physical parameters, a smooth chosen angular section, and a finite menu at positive outer cut. It does not claim a uniform cutoff limit, arbitrary angular harmonic subspace, noncommuting nonlinear polarizations, fluctuating corner data, or the preparation of these vectors through a full spacetime evolution. The actual constraint and clock prescriptions of \cite{Chandra} in the full theory remain separate questions. In particular no universal physical requirement of bare coherent-center calibration, nor a violation of quantum focusing, follows from our theorem. The mathematical incompatibility is conditional on that additional calibration and on positivity of the receiver, within the stated incoming canonical restriction.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation.

\end{document}